\documentclass[12pt,letterpaper]{article}
\usepackage[left=65bp,right=65bp,top=67bp,bottom=64bp,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,booktabs}
\definecolor{ink}{HTML}{142C40}
\definecolor{teal}{HTML}{006B65}
\definecolor{rust}{HTML}{AC4527}
\definecolor{quiet}{HTML}{456075}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdftitle={Prediction and fractional degree in Gaussian rank geometry},
 pdfauthor={Michael J Reale, Ph.D.},pdfsubject={Graviterra | Gaussian reconstruction}}
\makeatletter
\def\ps@journal{%
  \def\@oddhead{\sffamily\small\color{teal}GRAVITERRA\hfill\rmfamily\color{quiet}Prediction and fractional degree}%
  \def\@oddfoot{\small\color{quiet}M.~J.~Reale\hfill\color{teal}\thepage}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}

\newcommand{\R}{\mathbb R}
\newcommand{\pp}[1]{\left(#1\right)_{+}}
\newcommand{\G}{G_X}
\newcommand{\rate}{\rho_X}
\newcommand{\graph}{\operatorname{gr}}
\newcommand{\Dref}[1]{\texttt{#1}}
\newcommand{\topic}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\tagline}[1]{\par\smallskip{\sffamily\bfseries\color{teal}#1}\enspace}
\newtheorem{thm}{Theorem}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\renewcommand{\baselinestretch}{1.06}
\begin{document}
\thispagestyle{empty}
{\sffamily\small\bfseries\color{teal}GRAVITERRA\hfill 23 DECEMBER 2026}\par
\smallskip\hrule\bigskip
{\sffamily\bfseries\fontsize{20.74}{25}\selectfont\color{ink}
Prediction and fractional degree\\in Gaussian rank geometry\par}
\medskip
{\large Michael J Reale, Ph.D. \quad {\small AI assistance from ChatGPT Astra}}\\
{\sffamily\color{quiet}Graviterra}\par
\bigskip
\tagline{Abstract}
Consider an operator on a rational vector space equipped with a family
of observed subspaces and a normalized rank. How much of the operator
can these relations predict on their quotients? We optimize over relations
accepting consecutive iterates, charging a variable fraction of the last
rank increment. The optimal gain is the integrated distribution function
of a unique measure on $[1,\infty)$ of mass at most one.
The lower endpoint of its support gives the sharp prediction rate. The curve at length
two determines the distance of the operator graph from the observations.
In a Gaussian function quotient, vanishing of the measure characterizes
the orbit of a specified shear. In a shared family of twelve copies we
exhibit conjugate operators with identical integer samples but prediction
rates $5/12$ and $1/2$. They simultaneously realize the sharp lower
and upper curves consistent with those samples.

\topic{A distinction between three observations}
Suppose the same observations are made on every copy of a system.
On some copies let the evolution be the identity, on others doubling,
and on the remainder a shear $U$. In the model below the counts can
change under a rational change of coordinates preserving all the original
relations. We compare two assignments.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
 & Identity & Doubling & Shear & Prediction rate & Gain at $12/5$\\
\midrule
$X_1$ &5&5&2&$5/12$&$0$\\
$X_2$ &6&4&2&$1/2$&$1/5$\\
\bottomrule
\end{tabular}
\end{center}
Here $s_+=\max(s,0)$. All their integer gains agree. In fact both give
$\pp{5m/6-2}$ at each positive integer $m$. A fractional length changes
the price of the final coordinate in a finite test. Every tuple still
has an integer number of entries.

The distinction is between changing coordinates on vectors, optimizing
over observed relations, and retaining the ranks of individual tests
after the operator has been added. We prove that these procedures
recover, respectively, the support of the three actions, the unordered
pair of visible shares, and the ordered pair. Each statement uses the
same family of shared observations.
\newpage
\topic{Rank, prediction and the degree law}
\label{sec:rank}
Let $W$ be a rational vector space. For each finite $I$, let
$\A_I$ consist of distinguished linear subspaces of $W^I$, called
arithmetic relations. Include the zero and full spaces and close under
finite intersections, sums, and rational matrix images and inverse
images across arities. Assume strictly increasing modular ranks $r$ with
$r(0)=0$ and $r(W^I)=|I|$. Require rank-nullity for maps with
distinguished graphs on distinguished domains, with images and kernels
distinguished. These rules give additivity on products. Require
completeness for the metric
\[
 d(P,Q)=r(P)+r(Q)-2r(P\cap Q).
\]
In particular increasing and decreasing sequences have limits, since
their distances are differences of ranks. Inclusion passes to limits
by continuity of intersection. Indeed intersection with any fixed
subspace contracts $d$ by modularity. Projection does also, by rank-nullity. Require that
the limit of a decreasing sequence is its set-theoretic intersection.

A diagram $\D\subseteq\A$ of observations has the same closure properties
and is closed for $d$. Call its members observed. A mark $X$ is a
linear endomorphism with $\graph X\in\A_2$ such that $XP\subseteq P$
for every $P\in\D$, acting coordinatewise. The condition
$\graph X\in\D_2$ is stronger.

\tagline{Prediction on a quotient}
For $V=W^J$ in any finite width, take observed $Z\subseteq V$ and
$R\subseteq V^2$ with $Z^2\subseteq R$ and
$\{y:(0,y)\in R\}=Z$. Thus $R$ induces a single-valued map on a
subspace of $V/Z$. Write $D_R$ for its domain upstairs and set
\[
 E_X(R)=\{x:(x,Xx)\in R\},\qquad
 b=r(D_R)-r(Z),\qquad e_X=r(E_X(R))-r(Z).
\]
Here $0\le e_X\le b$. The \emph{prediction rate} $\rate$ is the least
$c\ge0$ for which $e_X\le cb$ for all these tests. The inequality holds
at the infimum and $0\le\rate\le1$. A mark $U$ with $\rho_U=0$ is
called avoiding. We assume such a reference exists when relating
the curve to prediction. Section~\ref{sec:model} specifies it for the
Gaussian case.

\tagline{Projected experiments}
Fix $P\in\D_I$ and coordinate selections
$B,A:W^I\to W^J$ and $L:W^I\to W^K$. Coordinates may repeat. Allowing
rational matrices instead gives the same tests by introducing auxiliary
coordinates. For an assignment $T$ define
\[
 F(T)=\{Lv:v\in P,\ Av=TBv\},\qquad S_T=r(F(T)).
\]
The score is used for marks, while $F(T)$ itself makes sense for any
linear map preserving the diagram. Recording all coordinates gives
the kernel rank. Projecting to fewer coordinates can change the sign
of a score difference.
\newpage

\topic{The optimal gain from consecutive values}
For $q=m+t$, $m\ge1$ integral and $0\le t\le1$, consider
$P\in\D$ on $m+1$ entries in $V=W^J$. Write $BP$ for its projection
to the first $m$ entries. Put
\begin{align*}
 y_X(P)&=r\{v\in V:(v,Xv,\ldots,X^m v)\in P\},\\
 C_t(P)&=(1-t)r(BP)+t r(P),\\
 H_X(P,q)&=q\,y_X(P)-C_t(P).
\end{align*}
For width one set $\G(q)=\sup_P H_X(P,q)$, and put $\G(q)=0$ for
$q\le1$. At $t=0$, forgetting the final entry and then allowing it to
be arbitrary cannot decrease gain. This gives the same optimum as
$t=1$ at the preceding length when $m\ge2$. At $q=1$ the gain is
nonpositive and $P=0$ attains zero.

\begin{thm}[Fractional degree law]\label{thm:law}
The maximum at width $J$ is $|J|\G(q)$. The curve is convex,
nondecreasing and $1$-Lipschitz. There is a unique positive Borel
measure $\mu_X$ on $[1,\infty)$ of mass at most one with
\begin{equation}\label{eq:law}
 \G(q)=\int_{[1,\infty)} (q-d)_+\,d\mu_X(d).
\end{equation}
For an avoiding reference $U$ we have
\begin{align}
 \G(q)=0 &\ \Longleftrightarrow\ q\rate\le1, \label{eq:rate}\\
 q|S_X-S_U| &\le r(BP)+|J|\G(q) \quad (q\ge1).
 \label{eq:estimate}
\end{align}
In \eqref{eq:estimate} the letters refer to an arbitrary projected
experiment of Section~\ref{sec:rank}. Moreover
\[
 \min_{P\in\D_2}d(P,\graph X)=1-\G(2),
 \qquad \graph X\in\D_2\ \Longleftrightarrow\ \mu_X=\delta_1.
\]
\end{thm}

\tagline{Existence and width}
For $m$ fixed the length test uses $B$ for the prefix and $A$
for the suffix of length $m$. Its gain equals
\[
 q\,r(P\cap T_X)+(1-t)r(P\cap\ker B)-r(P),
\]
where $T_X$ is the space of trajectories. The first-coordinate projection
identifies $P\cap T_X$ with the successful inputs. Each intersection
term is supermodular in $P$ by modularity and inclusion of the sum of
two intersections in the intersection of the sum. Consequently the
nonnegative deficiency from the supremum is submodular and continuous.
\newpage

Choose relations whose deficiencies are at most $2^{-i}$.
The join of a finite tail from $i$ through $j$ has deficiency at most
$\sum_{k=i}^j2^{-k}$. First pass to the increasing limit in $j$, then
to the decreasing limit in $i$. The result is a maximizer. Joins of
maximizers maximize as well, so taking a sequence approaching the
supremal rank of a maximizer and joining it gives the greatest maximizer.

Project an arbitrary relation onto the trajectory of one coordinate
of $J$. Apply rank-nullity to this projection on $P$, $P\cap T_X$ and
$P\cap\ker B$. For each intersection its projected image is contained
in the corresponding intersection of the projected relation. The
kernel is the intersection with the relation having that coordinate
identically zero. Hence the gain is at most the sum of the gains
on the projection and the kernel, with the zero coordinate removed.
Induction gives the bound $|J|\G(q)$. A product of optimizers attains it.

\tagline{Why the curve is convex across integers}
For an arithmetic $K\subseteq W$, let $E_j(K)$ be the least observed
relation containing the trajectories of $K$ with $j$ entries.
Such hulls exist by taking a decreasing sequence of finite intersections
approaching the infimal rank and using strict increase of rank.
Write $h_j=r(E_j(K))$ and $h_0=0$.

The prefix of $E_{j+1}$ is exactly $E_j$, by minimality and inverse
projection. Its suffix lies in $E_j$ since $X$ preserves $E_j$.
Deleting the first coordinate therefore embeds the fibre over zero
of the prefix map into the corresponding fibre for $E_j$.
Consequently $h_{j+1}-h_j$ decreases. The linear interpolation $h(q)$
of these ranks is concave and nondecreasing. We have
\begin{equation}\label{eq:hull}
 \G(q)=\sup_{K\in\A_1}\{q\,r(K)-h(q)\},\qquad q\ge1.
\end{equation}
Indeed $E_{m+1}(K)$ accepts $K$ and costs $h(q)$. Conversely for
any $P$ choose its set of successful inputs as $K$. The hull then lies
in $P$, reducing the charge. This proves \eqref{eq:hull}.

Each function on the right is convex with upward slope at most one
because $r(K)\le1$. The zero relation gives zero. Their supremum
is convex and nonnegative, vanishes at $1$, and thus is nondecreasing
to its right. Extension by zero gives the asserted global properties.

\tagline{Recovering the measure}
The right derivative $(\G)'_+$ is nondecreasing, right-continuous, zero
below one, and bounded by one. Take its Stieltjes measure. Integrating
the derivative and using Tonelli gives \eqref{eq:law}, and differentiating
from the right recovers $\mu_X([1,q])$. This proves uniqueness.
This is the integrated-distribution construction of \cite{GB} with the
missing mass assigned to infinity. The rank optimization supplies the
curve to which it applies.
\newpage
\topic{Why the prediction rate is exact}
We prove \eqref{eq:rate} and \eqref{eq:estimate} in two directions.
Quotient tests generate trajectories, and a reachability construction
extracts a quotient test from any system of equations.

\begin{lemma}[From predictions to trajectories]\label{lem:forward}
For every observed quotient test $(R,Z)$ on $W^J$,
\[
 q e_X-b\le |J|\G(q)\qquad (q\ge1).
\]
\end{lemma}
\begin{proof}
Take the observed relation on $m+1$ entries with each consecutive
pair in $R$. It accepts the trajectory of any $x\in E_X(R)$ since $X$
preserves $R$. The first entry costs at most $r(D_R)$. Each further
entry costs at most $r(Z)$ by the vertical condition on $R$ and rank-nullity
for each prefix projection. Thus the interpolated charge is at most
$r(D_R)+(q-1)r(Z)$. Subtract this from $q\,r(E_X(R))$ and use the
width bound.
\end{proof}

\tagline{Reachability}
For an observed $P$ and maps $B,A$ as in Section~\ref{sec:rank},
put $P_Y=P\cap B^{-1}Y$ and take the increasing sequence
\[
 Z_0=0,\qquad Z_{i+1}=A P_{Z_i},\qquad Z=\lim_i Z_i.
\]
This is the second Wong sequence for the pair of maps on $P$,
compare \cite[Section 2.2]{IQS}. Here the limit is in rank distance.
The operations involved are continuous. For inverse images this follows
by restricting to the image of the map and applying rank-nullity.
In particular $A P_Z=Z$. More generally every mark $T$ satisfies
\begin{equation}\label{eq:reach}
 (A-TB)P_Z=Z.
\end{equation}
Indeed $(A-TB)P_{Z_i}\subseteq Z_{i+1}$ because $T$ preserves
$Z_i$. At $i=0$ this is equality. Inductively the image contains $Z_i$
from the previous step. Adding back $TBv\in Z_i$ for $v\in P_{Z_i}$
proves equality at the next step. Passage to the limit gives
\eqref{eq:reach}.

Define $Q=P_Z$ and
\[
 R=(B,A)P+Z^2,\qquad K_T(P)=P\cap\ker(A-TB).
\]
Then $(R,Z)$ is an observed quotient test. Indeed the vertical
condition follows from $A P_Z=Z$. Its input cost is
\[
 b=r(BP+Z)-r(Z)=r(P)-r(Q)\le r(BP).
\]
\newpage
\begin{lemma}[Exact residual rank]\label{lem:residual}
For this test and any mark $T$,
\[
 r(K_T(P))=r(Q)-r(Z)+e_T.
\]
In particular $r(K_U(P))\le r(P\cap\ker B)$ for an avoiding $U$.
\end{lemma}
\begin{proof}
We have $E_T(R)=B K_T(P)+Z$. To see the nontrivial inclusion,
represent a successful pair modulo $Z$ by $v\in P$. Its residual
$(A-TB)v$ lies in $Z$ because $TZ\subseteq Z$. By \eqref{eq:reach}
subtract a point of $Q$ with this residual, leaving the input unchanged
modulo $Z$. Now $e_T$ is the rank increment of $B K_T(P)$ over its
intersection with $Z$. By rank-nullity this is
$r(K_T(P))-r(K_T(Q))$. Equation~\eqref{eq:reach} gives
$r(K_T(Q))=r(Q)-r(Z)$. For $T=U$ the excess vanishes and
$r(BQ)\le r(Z)$, giving the last assertion.
\end{proof}

\tagline{Completing the proof of Theorem~\ref{thm:law}}
The last assertion, applied to prefix and suffix, bounds the accepted
$U$-rank by the cost of the final fibre. Induction on the length,
using that every successful trajectory has a successful prefix, gives
$m y_U(P)\le r(BP)$ and $(m+1)y_U(P)\le r(P)$.
Hence $q y_U(P)\le C_t(P)$ for every trajectory relation.

For a trajectory test on $P$, use the same prefix and suffix maps to
form $Q,R,Z$ as above. Then $y_X(P)-y_U(P)=e_X$. Restricting to $Q$
keeps every successful $U$-trajectory, since $e_U=0$ and ranks are
strict. The fibre of $B$ over zero is unchanged. Thus
\[
 q y_X(P)-C_t(P)
 =q y_U(Q)-C_t(Q)+q e_X-b\le q e_X-b.
\]
This proves vanishing if $q\rate\le1$. The reverse follows from
Lemma~\ref{lem:forward}. For $q\le1$ both sides hold automatically.

For a projected experiment, subtract the kernel rank on
$P\cap\ker L$ from that on $P$. Each kernel rank increases from $U$
to $X$ by an excess $e_X\ge0$ for its own quotient test, with input
cost at most $r(BP)$. Lemma~\ref{lem:forward} bounds each increase
by $(r(BP)+|J|\G(q))/q$. The absolute difference satisfies the
same bound, proving \eqref{eq:estimate}.

Finally the gain on a binary relation at length two is
$2r(P\cap\graph X)-r(P)=1-d(P,\graph X)$. Its maximum is attained.
Equation~\eqref{eq:law} gives $\G(2)=1$ precisely for unit mass
concentrated at one. This proves the distance and recognition formulas.
\hfill$\square$
\newpage
\topic{A cost defined by the readout itself}
For an experiment $F$ of Section~\ref{sec:rank}, take the least observed
hull $H_j(F)$ of all lists
\[
 (y,Ty,\ldots,T^{j-1}y),\qquad y\in F(T),
\]
jointly over \emph{all} linear preservers $T$ of $\D$, including maps
without arithmetic graph. Write $b_j=r(H_j(F))$ and
\[
 C(F)=\sup_{j\ge1}(b_j-jS_U).
\]
The same assignment of response subspaces to these maps gives the
same cost, even if different witnesses present the experiment.

\begin{thm}[Readout optimization]\label{thm:readout}
For all $q\ge1$ and fixed output width $K$,
\[
 0\le C(F)\le r(BP),\qquad
 |K|\G(q)=\max_F\{q(S_X-S_U)-C(F)\}.
\]
\end{thm}
\begin{proof}
The generic trajectory bound on $H_j$ gives $b_j\ge jS_U$.
For the opposite estimate, chain $j$ witnesses $v_i\in P$ with
$Av_i=Bv_{i+1}$ for $i<j$ and $Av_j\in BP$. Their readouts contain
$H_j$ as a subspace because $v,Tv,\ldots,T^{j-1}v$ are valid witnesses.
Let $D_j$ be the possible first inputs of this chain and put $D_0=BP$.
Then $D_j\subseteq D_{j-1}$ by truncation. With
$P_j=P\cap A^{-1}D_{j-1}$ the possible first witnesses, the image
$(A-UB)P_j$ lies in $D_{j-1}$ by preservation. Thus
$r(P_j)\le r(D_{j-1})+r(K_U(P))$.
Joining a first witness to the remaining chain subtracts
$r(D_{j-1})$ from the sum of ranks for $j>1$, by the matching
equation. The chain costs at most $r(BP)+j\,r(K_U(P))$.
Its observed zero-readout subspace contains the $U$-trajectories
from $K_U(P)\cap\ker L$. The generic trajectory bound gives a
cost of at least $j$ times their starting rank.
Subtraction gives $b_j\le r(BP)+jS_U$.

As before, the prefix of $H_{j+1}$ is $H_j$ and the suffix lies in
$H_j$. The increments of $b_j$ decrease to $S_U$ by these bounds.
The test on $H_{m+1}$ accepts $F(X)$ and costs at most $C(F)+qS_U$,
giving the upper bound for the maximum.

Take a maximizing trajectory test $P$ at width $K$ with first-entry
readout, input the prefix and output the suffix. Now $H_{m+1}\subseteq P$.
The map $A-UB$ carries $H_{m+1}$ into $H_m$, and its kernel there
injects by first projection into $F(U)$. Hence $b_{m+1}-b_m\le S_U$,
forcing equality for all following increments. Thus $C(F)+qS_U=
(1-t)b_m+t b_{m+1}\le C_t(P)$. This proves attainment.
\end{proof}
\newpage
\topic{The Gaussian rank geometry}\label{sec:model}
We recall the concrete input to the argument. Fix a cofinal ultrafilter
$\mathcal U$ on the positive integers and a finite nonempty set of
components $\Lambda$. At depth $N$ put
\[
 R_N=\mathbb Z/2^N\mathbb Z,\qquad M=2N^4,\qquad
 V_N=\big((\textstyle\bigwedge R_N^3)^{\otimes M}\big)^\Lambda.
\]
Here the exterior algebra has the standard eight monomials.
A vector is represented by a sequence of functions
$f_N:V_N^N\to V_N$. Identify two sequences if their difference has
zero length, where
\[
 \ell(f)=\lim_{\mathcal U}
       \frac{\log|\operatorname{im} f_N|}{\log |V_N|}.
\]
The elementary inequality $\ell(f+g)\le\ell(f)+\ell(g)$ makes the
quotient $W$ an additive group. For subgroups $P_N\le V_N^J$ form
the arithmetic relation $\widehat P$ of tuples admitting representatives
taking values jointly in $P_N$ at each depth. Its rank is
\[
 r(\widehat P)=\lim_{\mathcal U}\frac{\log|P_N|}{\log|V_N|}.
\]
We use the realization results in \Dref{HatLength}, \Dref{HatTable},
\Dref{HatCompact} and \Dref{ShearFrames}. These relations form a
complete ranked system as above. Multiplication by every nonzero
integer is bijective on $W$, giving its rational structure. The
automorphism $U$ comes from $v\mapsto v+2f$ fixing $f,r$ in an
ordered basis $v,f,r$, extended to the exterior algebra and applied
on every tensor factor of each component.

\tagline{Two observation diagrams}
In an invertible basis of the eight-dimensional module, repeated in
each slot, index the basis by $\{0,1\}^3$. For a word $w$ retain
only its coordinates satisfying
\[
 \sum_{i=1}^M\sum_{j=1}^3 c_j\,(-1)^{w_{ij}}\ \ge\ t N^2 .
\]
These cuts are lifted by the hat construction. All real $c_j,t$ and
bases may vary with depth. Take rational operations and rank closure.

In the \emph{shared} diagram every component uses the same basis and
score at each depth. In the \emph{full} diagram they may vary by
component and we also include graphs of component selectors
(each output copies one input or takes zero). The original model
has $\Lambda=\mathrm{GL}_3(\mathbb F_2)$, with $168$ elements.
The twelve-copy example below uses the shared diagram with
$|\Lambda|=12$. Its individual component selectors preserve the
observations, but their graphs need not belong to them.
\newpage
\topic{Recognition and the role of the observations}
Say $X\sim_{\D}Y$ when a rational bijection $j:W\to W$ satisfies
$jX=Yj$ and $jP=P$ for every observed relation in every arity.
This asks for a bijection of vectors. It does not require $j$ to
preserve arithmetic predicates outside $\D$ or their ranks.

\begin{thm}[Gaussian orbit criterion]\label{thm:orbit}
In the full and shared diagrams, $U$ is an avoiding mark.
For every mark $X$ the following conditions are equivalent.
\[
 X\sim_{\D} U
 \ \Longleftrightarrow\ \mu_X=0
 \ \Longleftrightarrow\ \rate=0
 \ \Longleftrightarrow\ S_X=S_U\text{ in every projected experiment}.
\]
\end{thm}
\begin{proof}
We invoke two results of the Gaussian formalization. The shear has
arithmetic graph, preserves the observations, and has $E_U(R)=Z$
in every quotient test. See \Dref{ScalarSevenLaw} for the original
model and \Dref{ScalarCycleCuts} for the shared diagram.
The orbit theorem \Dref{ScalarAllOperators}, result
\Dref{orbit\_tests}, applies in the arithmetic function quotient
to a rank-closed rational diagram with such a reference. For an
arithmetic mark it identifies conjugacy to $U$ with
$E_X(R)=Z$ for every quotient test. This is the step that produces
an actual bijection, beyond rank comparisons.

Strict rank identifies this condition with $\rate=0$. Equations
\eqref{eq:law} and \eqref{eq:rate} identify the latter with
$\mu_X=0$. Equation~\eqref{eq:estimate} then gives score equality
by letting $q$ tend to infinity. Conversely, the experiment with
$P=R$ and first-entry readout gives $r(E_X(R))=r(E_U(R))$.
\end{proof}

\tagline{Three actions on shared components}
Choose disjoint sets of components with fractions $a$ and $b$ of
the total. Let $X$ act as $I$ on the first set, $2I$ on the second,
and $U$ elsewhere. Each component mask preserves every shared
relation. The coordinate formulas thus define a mark. For any
fixed experiment,
\begin{equation}\label{eq:mix}
 S_X=aS_I+bS_{2I}+(1-a-b)S_U .
\end{equation}
Indeed witnesses can be masked and added independently, so the
image is the direct sum of the corresponding masked images for
the three uniform actions. In any uniform image all single components
have equal rank by permutation symmetry. The masks are arithmetic,
so rank additivity gives \eqref{eq:mix}. In particular the kernel
ranks of $X-I$ and $X-2I$ are $a,b$ respectively, by avoidance.
These two scores therefore determine every projected score.
\newpage
\topic{The curve of a mixture}
\begin{thm}\label{thm:mix}
Whenever \eqref{eq:mix} holds for every experiment with $a,b\ge0$,
$a+b\le1$ and $U$ avoiding,
\begin{align*}
 \G(q)&=\pp{qa-1}+\pp{qb-1}, &\rate&=\max(a,b),\\
 \mu_X&=a\delta_{1/a}+b\delta_{1/b}.
\end{align*}
Terms of weight zero are omitted. Equal shares contribute at a
single location with their masses added.
\end{thm}
\begin{proof}
Take a width-one trajectory test $P$ with $q\ge1$. Use its residual
quotient relation of Lemma~\ref{lem:residual}, writing $c$ for
its input cost to avoid confusion with the second share.
For $\lambda=1,2$ let
\[
 e_\lambda=y_{\lambda I}(P)-y_U(P).
\]
These are the excess ranks of the corresponding quotient tests.
In particular $0\le e_\lambda\le1$. The successful inputs modulo
$Z$ for $I$ and $2I$ are disjoint except at zero since the relation
is single-valued there. By modularity $e_1+e_2\le c$.
The argument following Lemma~\ref{lem:residual} gives
$q y_U(P)-C_t(P)\le-c$. Applying \eqref{eq:mix} to the first-entry
readout now gives
\[
 H_X(P,q)\le q(ae_1+be_2)-c
 \le (qa-1)e_1+(qb-1)e_2
 \le \pp{qa-1}+\pp{qb-1}.
\]

For the reverse inequality select the letters $\lambda=1,2$ whose
corresponding terms are strictly positive. Take the sum of their
full trajectory spaces
\[
 \{(x,\lambda x,\ldots,\lambda^m x):x\in W\}.
\]
This is observed and its charge is at most the number of selected
letters, even when the shorter prefix has length one. For each
selected action all inputs succeed. By \eqref{eq:mix} the accepted
rank is at least the sum of the selected shares. This realizes the
upper bound. For $q\le1$ both sides vanish. Uniqueness of the measure
and the vanishing criterion complete the proof.
\end{proof}

The curve thus recovers the unordered pair $\{a,b\}$ including
multiplicities. At an atom $d$ the number of shares equal to $1/d$
is $d\mu_X(\{d\})$. Fill any vacant positions with zero. The missing
mass is exactly the share of the shear. Assigning the
observed kernel ranks to their two specific equations recovers the
ordered pair $(a,b)$.
\newpage
\topic{A collision in twelve copies}
We first determine which changes in the fractions preserve the action
on the observed vector space.

\begin{prop}\label{prop:vector}
Two assignments of the three actions to shared components are
conjugate over $\D$ if and only if the sets of actions occurring
in them coincide.
\end{prop}
\begin{proof}
The presence of $I$ or $2I$ is detected by a nonzero eigenvector
of the corresponding eigenvalue. The presence of $U$ is detected by
$(X-I)(X-2I)\ne0$. Indeed $U-I$ and $U-2I$ are injective by
avoidance. These are invariants of conjugacy.

Use the finite-power theorem
\Dref{Hat.FiniteCopies.charts} from \Dref{ScalarCopiesChart}.
For every positive finite $k$ there is a bijection $W\to W^k$
under which every arithmetic predicate holds exactly when it holds
in each of the $k$ coordinates. The graphs of addition and rational
scaling show that this map is rational linear. Arithmetic graphs
also give intertwining of every uniform action.

Write $C\subset W$ for vectors constant across components.
Broadcasting a single component to all components is arithmetic,
so the bijection restricts to $C\to C^k$ by the fixed-point
equations for these broadcasts. Identify $W$ with $C^\Lambda$ by
all broadcasts at once. The shared relations hold precisely when
they hold on each broadcast, by preservation under selectors and
reassembly by masks. Now take as common index set all pairs of
components from the two assignments with the same action. Both
projections have nonempty fibres. On either side use the indicated
bijections of $C$ to split each component over its fibre.
Both identifications give the same coordinatewise actions and
predicates, hence give the required conjugacy.
\end{proof}

\tagline{The two marks}
Return to the counts $(5,5,2)$ and $(6,4,2)$ on the first page.
Both have all three actions. Theorem~\ref{thm:mix} gives
\[
 \mu_1=\tfrac56\delta_{12/5},\qquad
 \mu_2=\tfrac12\delta_2+\tfrac13\delta_3,\qquad
 \rho_1=\tfrac5{12},\qquad \rho_2=\tfrac12 .
\]
The curves $G_1,G_2$ vanish up to $2$ and coincide with $5q/6-2$
from $3$ onward. Thus every integer sample agrees. At the fractional
length $12/5$ their values are $0$ and $1/5$.
The two actions are conjugate over the shared observations, while
their projected scores already differ on the equation $Xx=x$.
\newpage

\topic{Sharp uncertainty between samples}
For every mark the integer samples determine
\[
 p_k=\G(k+1)-2\G(k)+\G(k-1)
     =\int(1-|d-k|)_+\,d\mu_X(d),\qquad k\ge1.
\]
This follows by taking the second difference of each hinge in
\eqref{eq:law}. Conversely $G_X(0)=G_X(1)=0$, so the $p_k$
determine all integer samples. Each unit of mass at $k+t$ is
distributed to $k$ and $k+1$ in proportions $1-t,t$. For both
examples only $p_2=1/2$ and $p_3=1/3$ are positive.

\begin{thm}\label{thm:band}
Every mark with $G_X(m)=(5m/6-2)_+$ at the positive integers obeys
\[
 G_1(q)\le\G(q)\le G_2(q)\quad(q\in\R),
 \qquad 5/12\le\rate\le1/2 .
\]
The greatest possible difference between two such curves is $1/5$.
\end{thm}
\begin{proof}
Monotonicity forces vanishing through $2$. Convexity forces
linearity from $3$ onward since each triple of consecutive samples
there is collinear. On $[2,3]$ use the chord between $2$ and $3$
as upper bound and extrapolate the chord between $3$ and $4$
to the left as lower bound. Including nonnegativity gives
\[
 \max(0,5q/6-2)\ \le\ \G(q)\ \le\ (q-2)/2 .
\]
The endpoints of this interval are exactly $G_1(q),G_2(q)$.
Their gap reaches its maximum at $12/5$. Apply \eqref{eq:rate}
to their zero sets for the rate bounds. Both endpoints are realized.
\end{proof}

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(340,158)
\put(50,20){\color{quiet}\line(1,0){257}}
\put(50,20){\color{quiet}\line(0,1){129}}
\put(50,20){\color{teal}\linethickness{1.5pt}\line(2,1){240}}
\put(50,20){\color{rust}\linethickness{1.5pt}\line(1,0){96}}
\put(146,20){\color{rust}\linethickness{1.5pt}\line(6,5){144}}
\put(146,20){\color{ink}\linethickness{0.6pt}\line(0,1){48}}
\put(50,20){\color{ink}\circle*{4}}
\put(146,20){\color{rust}\circle*{4}}
\put(146,68){\color{teal}\circle*{4}}
\put(290,140){\color{ink}\circle*{4}}
\put(154,44){\makebox(0,0)[l]{\small$1/5$}}
\put(50,8){\makebox(0,0){\small$2$}}
\put(146,8){\makebox(0,0){\small$12/5$}}
\put(290,8){\makebox(0,0){\small$3$}}
\put(316,20){\makebox(0,0){\small$q$}}
\put(41,20){\makebox(0,0)[r]{\small$0$}}
\put(41,140){\makebox(0,0)[r]{\small$1/2$}}
\put(58,143){\makebox(0,0)[l]{\small$G(q)$}}
\put(178,101){\makebox(0,0){\color{teal}$G_2$}}
\put(231,67){\makebox(0,0){\color{rust}$G_1$}}
\end{picture}

{\small\color{quiet}The two realizable bounds between the only consecutive samples that leave a gap.}
\end{center}
\newpage

\topic{A continuum on the original space}
The endpoint examples use a common sensor on twelve components.
The following extension concerns the original full diagram. We give
the analytic deduction and specify the separate construction on
which it depends. Here each mark is a bijective arithmetic operator
preserving the observations. The abstract degree law does not
require bijectivity.

\tagline{Construction used}
The results in \Dref{ProbabilityMaskGaussian} and
\Dref{ProbabilityMaskOrbit} supply, for each
$a\in[5/12,1/2]$, an invertible arithmetic mark $X_a$ on the
$168$-component space satisfying \eqref{eq:mix} with $b=5/6-a$.
Every two such marks are conjugate over the full observations.

The splitting occurs inside the tensor coordinates. At depth $N$,
distinguish the first bit of each of the first $N$ exterior symbols
in the coordinate ordering of \Dref{ShearStage}. This gives $2^N$
indices. Two disjoint portions have sizes
$\lfloor 2^N a\rfloor$ and $\lfloor 2^N(5/6-a)\rfloor$. Apply the
identity and doubling on these portions and the shear on the remainder,
with the same rule in every frame component.

The key geometric input is preservation by partial copies of the
prefix indices. These operations commute with the shear, while
changing only the first $N$ slots of a word of length $2N^4$.
In any adapted basis, the possible displacement of the cut is
confined to the corresponding score boundary strip. The vanishing
rank estimate is used in \Dref{MatrixCuts}. The rank proportions
and rearrangements are separate steps. The former give the mixture
formula, while the latter give conjugacy since all three proportions
are positive throughout this interval.

\tagline{Consequences}
Theorem~\ref{thm:mix} gives
\[
 G_{X_a}(q)=\pp{qa-1}+\pp{q(5/6-a)-1},
 \qquad \rho_{X_a}=a .
\]
For $q\le2$ both terms vanish, and for $q\ge3$ both arguments
are nonnegative. Thus the entire family has the same integer
samples. At each fixed $q$ the value varies continuously with $a$
and the two endpoint parameters realize $G_1(q)$ and $G_2(q)$.
Theorem~\ref{thm:band} therefore gives the exact range at each $q$,
even within this single orbit. One fractional sample identifies
the parameter throughout this family, since
\[
 G_{X_a}(12/5)=\tfrac{12}5a-1,\qquad
 a=\tfrac5{12}\big(1+G_{X_a}(12/5)\big).
\]
This recovery is specific to the displayed family. Pointwise
attainability throughout a band does not imply that every convex
curve inside it occurs as a degree curve on this space.
\newpage
\renewcommand{\baselinestretch}{1.04}\small
\topic{Scope and proof record}
\tagline{Relation to prior work}
A modular lattice carrying a degree function and a rank also
appears in Harder--Narasimhan theory for codes \cite{HR}. Our
optimization varies the price of the final projection of a relation
on iterates. The joining argument acts separately at each price.
The hull formula then relates optimizations at different lengths.
The residual calculation uses a Wong sequence \cite{IQS}.
The convex reconstruction of a measure from its integrated
distribution is classical \cite{GB}. Here the extra statements
are the prediction threshold for the optimized function, its
readout interpretation, and the distinct classifications and sharp
sampling bounds realized by the Gaussian operators.

\tagline{Formal results}
The accompanying Lean modules have prefix
\Dref{TetraStereo.Gaussian}. The arithmetic model in the files is
\Dref{Hat.System}. Sections 2--5 give the rank arguments in general
mathematical language. The formal statements are for the systems and
hypotheses of their respective modules. A Lean column with $n$
transitions has $m=n+1$ entries in the integer convention here.

\begin{center}
\small
\begin{tabular}{@{}p{0.37\linewidth}p{0.57\linewidth}@{}}
\toprule
Result & Principal modules or declarations\\
\midrule
Degree, rate, distance, orbit &
\Dref{ScalarSevenLaw} (\Dref{Seven.marked}), \Dref{ScalarAllOperators}\\
Attainment and score bound &
\Dref{ScalarRealMaximum}, \Dref{ScalarRealCalibration}\\
Optimal readout &
\Dref{ScalarSignalRecovery} (\Dref{Signal.recovery})\\
Shared classification &
\Dref{ScalarRealTwelve} (\Dref{Cycle.three\_levels})\\
Integer collision and laws &
\Dref{ScalarCopiesTwelve}, \Dref{ScalarRealTwelve}\\
\midrule
Band and original-space family &
\raggedright 
\Dref{ScalarRealBracket}, \Dref{ProbabilityMaskBand}, \Dref{ProbabilityMaskOneOrbit} (\Dref{Seven.one\_orbit})\tabularnewline
\bottomrule
\end{tabular}
\end{center}

Both Lean 4.37.1 projects passed statement comparison and module
replay, including the full-space family and its single orbit.
The six targets include the rational matrix experiments.
The general estimates use the stated rank, closure and arithmetic
pullback hypotheses. The onset result uses an avoiding reference.

{\small\tagline{Authorship}
Michael J Reale directed the research. ChatGPT Astra is an AI
system used for mathematical development, Lean formalization,
literature comparison and manuscript drafting.}


\begingroup
\small
\begin{thebibliography}{3}\raggedright
\setlength{\itemsep}{1pt}
\bibitem{GB} A.~A. Gushchin and D.~A. Borzykh.
Integrated quantile functions: properties and applications.
\href{https://arxiv.org/abs/1801.00977}{arXiv:1801.00977}, Theorems 1--2.
\bibitem{IQS} G. Ivanyos, Y. Qiao and K.~V. Subrahmanyam.
Non-commutative Edmonds' problem and matrix semi-invariants.
\href{https://arxiv.org/abs/1508.00690}{arXiv:1508.00690}.
\bibitem{HR} H. Randriambololona.
Harder--Narasimhan theory for linear codes.
\href{https://arxiv.org/abs/1609.00738}{arXiv:1609.00738}.
\end{thebibliography}
\endgroup
\end{document}